\documentclass[11pt]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm}
\usepackage[margin=1in]{geometry}
\usepackage{microtype}
\usepackage{hyperref}
\hypersetup{colorlinks=true,linkcolor=blue,citecolor=blue,urlcolor=blue}
\hypersetup{pdftitle={A counterexample to local Tor-length bounds},pdfauthor={Yan-cheng Lin}}
\newcommand{\Q}{\mathbb Q}
\newcommand{\Tor}{\operatorname{Tor}}
\newcommand{\len}{\ell_R}
\newtheorem{theorem}{Theorem}
\newcommand{\PaperAuthors}{Yan-cheng Lin\thanks{\AuthorResearchContext}\\[4pt]
{\small Current affiliation:}\\
{\small Department of Medical Oncology}\\
{\small Lu'an Hospital of Traditional Chinese Medicine}\\
{\small Affiliated to Anhui University of Chinese Medicine}\\
{\small Lu'an, China}\\[3pt]
{\small ORCID: \href{https://orcid.org/0009-0000-8474-1268}{0009-0000-8474-1268}}\\
{\small \href{mailto:lin522026298@outlook.com}{\texttt{lin522026298@outlook.com}}}}
\newcommand{\PaperDate}{14 November 2026}
\newcommand{\AuthorResponsibility}{The author is responsible for the mathematical statements and the released proof companion.}
\newcommand{\AuthorResearchContext}{The author conducted this research independently.}
\newcommand{\PaperDOI}{10.5281/zenodo.24242080}

\title{A counterexample to local Tor-length bounds}
\author{\PaperAuthors}
\date{\PaperDate}
\begin{document}
\maketitle
\begin{center}\small DOI: \href{https://doi.org/\PaperDOI}{\texttt{\PaperDOI}}\end{center}

\begin{abstract}
We exhibit complete-intersection ideals generated by regular sequences of
lengths three and four in a four-dimensional regular local ring. Their
common quotient has length eight, and their Tor modules have lengths
$(8,22,22,8)$, with all higher Tor modules zero. Thus both the proposed
binomial lower bound in degree one and the proposed total-length bound
fail. The calculation uses a graded Koszul complex on a sixteen-dimensional
algebra. The local-ring statement and the Tor-length table are verified
in Lean.
\end{abstract}

\section{The counterexample}

Fernandez Boix and Lima Pereira~\cite{BLP} formulate local analogues
of the Buchsbaum--Eisenbud--Horrocks rank bounds. Let $(R,\mathfrak m)$
be a regular local ring of dimension $n$, and let $k\leq n$.
Their published Question~1 asks whether
\[
 \len\Tor_i^R(R/I,R/J)\geq
 \binom{k}{i}\len(R/(I+J))
\]
for every $0\leq i\leq k$, when $I$ contains a regular sequence of
length $k$, $J$ contains one of length $n$, and $I+J$ is
$\mathfrak m$-primary. Under these hypotheses, Question~2 asks for
the total-length bound
\[
 \sum_{i=0}^{n}\len\Tor_i^R(R/I,R/J)
 \geq 2^k\len(R/(I+J)).
\]
Conjecture~3 predicts equality in the first formula for every
$0\leq i\leq k$ when $I$ and $J$ are generated by regular sequences
of lengths $k\leq n-1$ and $n$.

These assertions appear on pp.~17--19 of the published paper.
They are Conjecture~4.2 and Questions~5.1 and~5.4 in
arXiv:2607.26118v1~\cite{BLPv1}.

The following example violates all three assertions with $n=4$ and
$k=3$. Throughout, $\len$ denotes composition length over $R$.

\begin{theorem}\label{thm:main}
Let
\[
 R=\Q[x,y,z,w]_{(x,y,z,w)},\qquad
 J=(x^2,y^2,z^2,w^2)R,
\]
and put
\[
 I=(x^2+xz,\ w^2+yw,\ y^2+z^2+xy+zw)R.
\]
The displayed generators of $I$ and $J$ are regular sequences, and
$I+J$ is $\mathfrak m$-primary, where $\mathfrak m=(x,y,z,w)R$.
Moreover,
\[
 \len(R/(I+J))=8,\qquad
 \bigl(\len\Tor_i^R(R/I,R/J)\bigr)_{i=0}^3=(8,22,22,8),
\]
and $\Tor_i^R(R/I,R/J)=0$ for $i\geq4$. In particular,
\[
 \len\Tor_1^R(R/I,R/J)=22<24=3\len(R/(I+J))
\]
and
\[
 \sum_{i=0}^{4}\len\Tor_i^R(R/I,R/J)
 =60<64=2^3\len(R/(I+J)).
\]
\end{theorem}

\section{A graded Koszul calculation}

\begin{proof}[Proof of Theorem~\ref{thm:main}]
The ring $R$ is regular local of dimension four, and its coordinate
squares form a regular sequence. Put $f_1=x^2+xz$ and $f_2=w^2+yw$.
The polynomial $f_1$ is monic in $x$, and the image of $f_2$ modulo
$f_1$ is monic in $w$, so they form a regular sequence in
$\Q[x,y,z,w]$. Their quotient is free over $\Q[y,z]$, with basis
$1,x,w,xw$. Set $s=y^2+z^2$ and $h=yz$. Multiplication by
$y^2+z^2+xy+zw$ is triangular in this basis, with diagonal
\[
 s,\quad s-h,\quad s-h,\quad s-2h.
\]
The determinant is nonzero in the domain $\Q[y,z]$. The adjugate
identity therefore shows that the multiplication map is injective. The three elements therefore form a regular
sequence before localization, and hence in $R$. Their ideal is proper
because all three vanish at the origin.

Write $C=R/J$. The sixteen squarefree monomials form a $\Q$-basis
of $C$. In this algebra, set
\[
 u=xy+zw,\qquad v=xz,\qquad t=yw.
\]
The generators of $I$ have residues $(v,t,u)$. We use the order
$(u,v,t)$ in the Koszul complex; permuting the list gives an
isomorphic complex.

The ideal $(u,v,t)C$ has graded dimensions $3,4,1$ in degrees
$2,3,4$. The three quadrics are independent. Multiplying $u$ by
$x,y,z,w$ gives the four squarefree cubics, and $xyzw$ also lies in
the ideal. Thus both $(u,v,t)C$ and $C/(u,v,t)$ have dimension eight.
Since the latter is supported at the origin, $I+J$ is
$\mathfrak m$-primary.

The middle Koszul differential is
\[
 d_2(p,q,r)=(-vp-tq,\ up-tr,\ uq+vr).
\]
It raises polynomial degree by two. Its rank on constant inputs is
three. For linear inputs, write $p_x,p_y,p_z,p_w$ for the coefficients of $p$,
and use analogous notation for $q,r$. The first coordinate of
$d_2(p,q,r)=0$ gives
\[
 p_y=p_w=q_x=q_z=0,
\]
the second gives $p_x=p_z=r_x=r_z=0$, and the third gives
$q_y=q_w=r_y=r_w=0$. The degree-one block is therefore injective
and has rank twelve. In degree two, the inputs $(zw,0,0)$, $(0,xz,0)$ and $(0,0,yw)$
map to $(0,xyzw,0)$, $(-xyzw,0,0)$ and $(0,0,xyzw)$.
These are three independent vectors in the degree-four component. That block has rank three. All higher blocks vanish, so
\[
 \operatorname{rank}_{\Q} d_2=3+12+3=18.
\]

The first differential has image $(u,v,t)C$ and rank eight.
The last differential is
\[
 d_3(c)=(tc,-vc,uc).
\]
Its ranks on input degrees zero, one and two are $1,4,3$.
For degree one, multiplication by $u$ is injective. In degree two, the choices $c=xz,yw,xy$ give
$(xyzw,0,0)$, $(0,-xyzw,0)$ and $(0,0,xyzw)$, respectively. Higher degrees give zero. Hence $d_3$
also has rank eight.

Tensor the Koszul resolution on the displayed generators of $I$
with $C$, and use the reordered bases above. The terms have dimensions $(16,48,48,16)$ and the differentials
have ranks $(8,18,8)$. Its homology dimensions are
\[
 16-8=8,\qquad
 48-8-18=22,\qquad
 48-18-8=22,\qquad
 16-8=8.
\]
The resolution has length three, so higher Tor modules vanish.
The residue field of $R$ is $\Q$; for these finite-length modules,
composition length equals rational vector-space dimension.
This proves the asserted table and inequalities.
\end{proof}

\section{Relation to the eight-point algebra}

The common quotient is the algebra of
Cartwright, Erman, Velasco and Viray~\cite[Proposition~5.1]{CEVV}.
Their ideal
\[
 (x_1^2,x_1x_2,x_2^2,x_3^2,x_3x_4,x_4^2,x_1x_4+x_2x_3)
\]
extends to $I+J$ in $R$ under
$(x_1,x_2,x_3,x_4)=(x,z,w,y)$. That paper studies its place on
the Hilbert scheme of eight points and proves its nonsmoothability.
Erman and Velasco~\cite[Proposition~4.5 of the author version]{EV}
subsequently relate the
associated exterior-flattening ranks to Koszul Betti numbers.
Here the algebra occurs as the common quotient of two
complete-intersection ideals, yielding the Tor-length inequalities
in Theorem~\ref{thm:main}.

\section{Formal verification}

The Lean companion proves Theorem~\ref{thm:main} over the displayed
localized polynomial ring, using a projective resolution of $R/I$.
It includes the regular-sequence hypotheses, the comparison of
composition length with rational dimension, the entire Tor table
and the vanishing in higher degrees.

The entry point is the module
\path{Gerstenhaber.LocalTorCounterexample.Counterexample16}.
Its main declaration is
\path{actual_local_tor_counterexample};
the table and vanishing statements are
\path{actualTor_length_table} and
\path{actualTor_length_high}.
The companion's statement map gives the full declaration names.

The development uses Lean~4.36.0-rc2 and mathlib revision
\begin{center}
\small\texttt{07977d2921637684e9ecdf70fc1927570233637d}.
\end{center}
The command \texttt{python3 tools/verify.py} in the companion
checks the source hashes, compiles the proof and audits the terminal
axioms. The only terminal axioms are
\texttt{propext}, \texttt{Classical.choice} and \texttt{Quot.sound}.
Integer rank certificates are checked inside Lean.

\section*{AI assistance}
GPT-series agents assisted with mathematical exploration, proof
development, Lean formalization and manuscript preparation.
\AuthorResponsibility


\begin{thebibliography}{9}
\raggedright

\bibitem{BLP}
A.~Fernandez Boix and B.~Lima Pereira,
\emph{Exploring a local variant of the
Buchsbaum--Eisenbud--Horrocks conjecture},
Proceedings of the Royal Society of Edinburgh Section~A: Mathematics
(2026), First View, 1--20. Published online 10 August 2026.
\href{https://doi.org/10.1017/prm.2026.10176}
{doi:10.1017/prm.2026.10176}.

\bibitem{BLPv1}
A.~F.~Boix and B.~K.~Lima-Pereira,
\emph{Exploring a local variant of the
Buchsbaum--Eisenbud--Horrocks conjecture},
arXiv:2607.26118v1 (2026).
\url{https://arxiv.org/abs/2607.26118v1}.

\bibitem{CEVV}
D.~A.~Cartwright, D.~Erman, M.~Velasco and B.~Viray,
\emph{Hilbert schemes of 8 points},
Algebra \& Number Theory \textbf{3} (2009), no.~7, 763--795.
\href{https://doi.org/10.2140/ant.2009.3.763}
{doi:10.2140/ant.2009.3.763}.

\bibitem{EV}
D.~Erman and M.~Velasco,
\emph{A syzygetic approach to the smoothability of zero-dimensional schemes},
Advances in Mathematics \textbf{224} (2010), no.~3, 1143--1166.
\href{https://doi.org/10.1016/j.aim.2010.01.009}
{doi:10.1016/j.aim.2010.01.009}.
Author version: \url{https://arxiv.org/abs/0812.3342v4}.

\end{thebibliography}
\end{document}